\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Tr}{\operatorname{Tr}}
\begin{document}
\title[Infinitely many Wilson primes on $y^2=x^p-x+a$]{Infinitely many Wilson primes\\ on the curves $y^2=x^p-x+a$}
\author{David Niedbala Giraudin}
\address{Independent researcher, France. ORCID 0009-0009-1526-1178}
\date{24 November 2026}
\begin{abstract}
For an odd prime $p$ and $a\in\F_p^\times$ let $A=\F_p[x,y]/(y^2-x^p+x-a)$, the coordinate ring of a curve of genus
$(p-1)/2$ with one point at infinity. With the notion of Wilson prime of \cite{G3}, we prove: if $P\in\F_p[y]$ is
irreducible and $P(y)$ is a prime element of $A$, then $P(y)$ is a Wilson prime if and only if $P''=0$. We deduce
that each of these rings has infinitely many Wilson primes, given explicitly: for $p\ge5$ the binomials $y^t-c$, with
$c$ a primitive root modulo $p$ and $t$ running through the powers of a suitable prime divisor of $p-1$ that are
congruent to $1$ modulo $p$. The proof rests on the criterion of \cite{G3} and on the fact that, on any curve
$y^2=f(x)$ in odd characteristic, the correction term of that criterion vanishes for the prime elements that are
polynomials in $y$.
\end{abstract}
\maketitle

\section{Statements}
We use the setting and notation of \cite{G3}. Let $k=\F_q$ of odd characteristic $p$, $f\in k[x]$ monic of odd degree
$\gamma=2g+1\ge3$ such that the affine curve $y^2=f(x)$ is smooth, and $A=k[x,y]/(y^2-f)$. Then $\deg x=2$,
$\deg y=\gamma$ for $\deg=-\operatorname{ord}_\infty$; $S=\{0,2,4,\dots\}\cup\{\gamma,\gamma+2,\dots\}$; the monomials
$m_j$ $(j\in S)$, $m_j=x^{j/2}$ or $x^{(j-\gamma)/2}y$, form a $k$-basis of $A$ with $\deg m_j=j$; for $d\in S$,
$d\ge2$, $V_d$ is the span of the $m_j$ with $j\in S$, $j-d\notin S$ and $W_d$ is the product of the non-zero elements of
$V_d$. A prime element $\pi$ of degree $d$ is a \emph{Wilson prime} if $W_d\equiv-1\pmod{\pi^2}$. Let $D$ be the
derivation of $A$ with $Dx=2y$, $Dy=f'(x)$. By \cite[Theorem 3]{G3} (here $h=0$, so $E=\tfrac12D^2$),
\begin{equation}\label{G3}
W_d\equiv-1+\pi\,\frac{\tfrac12D^2\pi+K_\pi D\pi}{(D\pi)^2}\pmod{\pi^2},
\end{equation}
where $K_\pi=-\mu(\varkappa)$ and $\varkappa$ is defined by the decomposition $R_0=R+\pi_1\varkappa$,
$R\in V_d\otimes A$, of the element $R_0\in A\otimes A$ such that $(x_1-x_2)R_0=(\pi_1-\pi_2)(y_1+y_2)$. Here
$a_1=a\otimes1$, $a_2=1\otimes a$ and $\mu$ is the multiplication.

\begin{proposition}\label{prop:K}
Let $P\in k[T]$ be of degree $n\ge1$ and such that $\pi=P(y)$ is a prime element of $A$. Then $R_0\in V_d\otimes A$,
where $d=\gamma n$; hence $\varkappa=0$ and $K_\pi=0$.
\end{proposition}
\begin{corollary}\label{cor:gen}
With the same hypotheses,
\[ W_d\equiv-1+\pi\,\frac{P''(y)f'(x)^2+2y\,f''(x)P'(y)}{2\,P'(y)^2f'(x)^2}\pmod{\pi^2}. \]
So $P(y)$ is a Wilson prime if and only if $P(y)$ divides $P''(y)f'(x)^2+2y\,f''(x)P'(y)$.
\end{corollary}
\begin{theorem}\label{thm:crit}
Assume that $f'$ is a non-zero constant (for instance $f=x^p-x+a$). Let $P\in k[T]$ be such that $P(y)$ is a prime
element of $A$. Then $P(y)$ is a Wilson prime if and only if $P''=0$.
\end{theorem}
Note that $y^2=f(x)$ is automatically smooth when $f'$ is a non-zero constant. In particular every prime element of
the form $y-c$ is then a Wilson prime. For some $f$ with constant derivative no $P(y)$ is a prime element (for
instance $f=x^9-x+a$ over $\F_3$), and the theorem is then empty.
\begin{theorem}\label{thm:inf}
Let $p\ge5$ be a prime, $a\in\F_p^\times$ and $A=\F_p[x,y]/(y^2-x^p+x-a)$. Let $r$ be a prime divisor of $p-1$,
chosen odd if $p\equiv3\pmod4$, let $o$ be the order of $r$ modulo $p$, and let $c$ be a primitive root modulo $p$.
Then for every $j\ge1$, with $t=r^{oj}$,
\[ y^{t}-c \]
is a Wilson prime of $A$, of degree $pt$. In particular $A$ has infinitely many Wilson primes.
\end{theorem}
Such an $r$ exists: if $p\equiv3\pmod4$ then $(p-1)/2$ is odd and at least $3$.
\begin{theorem}\label{thm:three}
Let $p=3$, $a\in\{1,2\}$ and $A=\F_3[x,y]/(y^2-x^3+x-a)$. For every $j\ge0$, $y^{4\cdot25^j}+y^{25^j}-1$ is a Wilson
prime of $A$ of degree $12\cdot25^j$.
\end{theorem}
For $a=2$ this is \cite[Theorem 5]{G1}. So for every odd prime $p$ and every $a\in\F_p^\times$ the ring
$\F_p[x,y]/(y^2-x^p+x-a)$, of genus $(p-1)/2$, has infinitely many Wilson primes. For $\F_q[t]$, infinitely many
Wilson primes were exhibited for many $q$ by Sauerberg, Shu, Thakur and Todd \cite{SSTT}, and for every $q$ by
Thakur \cite[Theorem 2.10]{T13}. Theorem~\ref{thm:crit} is the exact analogue, with $y$ in the role of $t$, of
Thakur's criterion for $\F_q[t]$ \cite[Theorem 2.9]{T13}, and the families of Theorems \ref{thm:inf},
\ref{thm:three} are built with the classical irreducibility theorems that are also used in \cite{SSTT,T13}. The question of generalising these phenomena to other
function fields is \cite[\S7.5, Question (2)]{T24}.

\section{Proofs}
\begin{proof}[Proof of Proposition \ref{prop:K}]
Write $P(T_1)-P(T_2)=(T_1-T_2)Q(T_1,T_2)$ and $f(X_1)-f(X_2)=(X_1-X_2)\Phi(X_1,X_2)$; $Q$ has degree $n-1$ in $T_1$
and $\Phi$ has degree $\gamma-1$ in $X_1$. Then
\[ (\pi_1-\pi_2)(y_1+y_2)=Q(y_1,y_2)\,(y_1^2-y_2^2)=Q(y_1,y_2)\,(x_1-x_2)\,\Phi(x_1,x_2), \]
so $R_0=Q(y_1,y_2)\Phi(x_1,x_2)$, as $A\otimes A$ is a domain. In the first variable $R_0$ is a combination, with
coefficients in $A$, of the elements $y^ix^j$ with $0\le i\le n-1$, $0\le j\le\gamma-1$. It suffices to show that
these elements lie in $V_d$. Now $y^ix^j=y^{\epsilon}f^{\lfloor i/2\rfloor}x^j$ with $\epsilon\in\{0,1\}$,
$\epsilon\equiv i\pmod2$; this is a combination of monomials $m_l$ with $l\equiv i\pmod2$ (because $\gamma$ is odd,
$\deg x^b y^\epsilon=2b+\epsilon\gamma\equiv\epsilon$) and $l\le\gamma i+2j$.

If $i\le n-2$, then $l\le\gamma(n-2)+2(\gamma-1)=d-2$, so $l-d<0$ and $m_l\in V_d$.

If $i=n-1$, then $l-d\equiv(n-1)-\gamma n\equiv1\pmod2$ and $l-d\le\gamma(n-1)+2(\gamma-1)-\gamma n=\gamma-2$. An odd
integer smaller than $\gamma$ is not in $S$, so $m_l\in V_d$.

Hence $R_0\in V_d\otimes A$, and by uniqueness of the decomposition, $R=R_0$, $\varkappa=0$.
\end{proof}
\begin{proof}[Proof of Corollary \ref{cor:gen}]
$D\pi=P'(y)f'(x)$ and $D^2\pi=P''(y)f'(x)^2+P'(y)\,f''(x)\,2y$. Insert this and $K_\pi=0$ in \eqref{G3}.
\end{proof}
\begin{proof}[Proof of Theorem \ref{thm:crit}]
Here $f''=0$ and $f'=c\in k^\times$, so by Corollary~\ref{cor:gen}, $\pi=P(y)$ is a Wilson prime if and only if $\pi$
divides $P''(y)$. But $\deg P''(y)\le\gamma(n-2)<\gamma n=\deg\pi$, so this means $P''(y)=0$ in $A$, i.e.\ $P''=0$, as
$k[y]\subset A$ is a polynomial ring.
\end{proof}
\begin{lemma}\label{lem:prime}
Let $f=x^p-x+a$, $a\in k$, and let $P\in k[T]$ be irreducible with a root $\theta$. Then $P(y)$ is a prime element of
$A$ if and only if $\Tr_{k(\theta)/\F_p}(\theta^2-a)\ne0$.
\end{lemma}
\begin{proof}
$A=k[y][x]/(x^p-x-(y^2-a))$, so $A/P(y)\cong k(\theta)[x]/(x^p-x-(\theta^2-a))$. A polynomial $x^p-x-\beta$ over a
finite field $F$ of characteristic $p$ is irreducible if and only if $\Tr_{F/\F_p}(\beta)\ne0$
\cite[Corollary 3.79]{LN}.
\end{proof}
\begin{proof}[Proof of Theorem \ref{thm:inf}]
Let $P=T^t-c$. As $r^o\equiv1\pmod p$, we have $t\equiv1\pmod p$ and $t>p$. \emph{Irreducibility.} By
\cite[Theorem 3.75]{LN}, $T^t-c$ is irreducible over $\F_p$ if every prime factor of $t$ divides the order $e$ of
$c$ in $\F_p^\times$ but not $(p-1)/e$, and $p\equiv1\pmod4$ if $4\mid t$. Here $e=p-1$, the only prime factor of $t$
is $r$, which divides $p-1$, and $4\mid t$ only if $r=2$, in which case $p\equiv1\pmod4$ by the choice of $r$.
\emph{Primality.} As $P$ is irreducible of degree $t$, $\Tr_{\F_p(\theta)/\F_p}(\theta^2)$ is the sum of the squares of
the roots of $P$, which is $e_1^2-2e_2=0$ because $t\ge3$; so
$\Tr_{\F_p(\theta)/\F_p}(\theta^2-a)=-ta=-a\ne0$, and $P(y)$ is a prime element by Lemma~\ref{lem:prime}, of degree
$\gamma t=pt$. \emph{Wilson property.} $P''=t(t-1)T^{t-2}=0$ since $p\mid t-1$; apply Theorem~\ref{thm:crit}.
\end{proof}
\begin{proof}[Proof of Theorem \ref{thm:three}]
Let $P_j=T^{4\cdot25^j}+T^{25^j}-1$. It is irreducible over $\F_3$: for $j=0$ directly, and for $j\ge1$ by
\cite[Theorem 3.35]{LN}, as in \cite{G1} (the roots of $P_0$ have order $80$, and $5$ divides $80$ but not
$(3^4-1)/80$). Its degree is $n\equiv1\pmod3$, the coefficients of $T^{n-1}$ and $T^{n-2}$ vanish, so the
sum of the squares of its roots is $0$ and $\Tr(\theta^2-a)=-na=-a\ne0$ and $P_j(y)$ is a prime element; and $P_j''=0$ because all exponents are congruent to
$0$ or $1$ modulo $3$. Apply Theorem~\ref{thm:crit}.
\end{proof}

\section{Numerical verification}
The ancillary script \texttt{verify\_wilson\_artin\_schreier.py} (pure Python) works with $f=x^p-x+a$ over $\F_p$
only; the general statements of Proposition~\ref{prop:K} and Corollary~\ref{cor:gen} (other $f$, other fields) are
not tested by it.

\emph{Part 1.} For $(p,a)=(3,1),(3,2),(5,1),(5,3),(7,2),(11,1)$ and all monic irreducible $P$ of degree at most
$5,5,3,3,2,1$ respectively ($309$ polynomials), it decides whether $P(y)$ is a prime element by
Lemma~\ref{lem:prime}; for the $227$ prime elements it computes $W_d$ modulo $\pi^2$ from the definition, checks
$W_d\equiv-1\pmod\pi$, checks that $R_0\in V_d\otimes A$, and compares the Wilson property with the condition $P''=0$.
There is no discrepancy; $38$ of these prime elements are Wilson primes.

\emph{Part 2.} For $y^4+y-1$ ($p=3$, $a=1,2$, degree $12$) and for $y^{16}-2$, $y^{16}-3$, $y^{16}-2$ ($p=5$,
$a=1,2,4$, degree $80$) it checks the irreducibility of $P$, the primality of $P(y)$, and the Wilson property from the
definition.

With a second program (FLINT library) the Wilson property was also verified from the definition for $y^{27}-2$ and
$y^{27}-6$ on $y^2=x^{13}-x+a$, $a=1,5$ (genus $6$, degree $351$), and $88$ further prime elements $P(y)$
with $P''=0$, for $p=3,5,7$ and of degree up to $56$, were found to be Wilson primes from the definition.

\section{Status and questions}
Proposition~\ref{prop:K}, Corollary~\ref{cor:gen} and Theorems \ref{thm:crit}, \ref{thm:inf}, \ref{thm:three} are
proved above, on the basis of \cite[Theorem 3]{G3}. Nothing in this note has been checked by a third party, and
\cite{G3} has not been either. For $p=7$, $11$, $17$ the smallest member of the family of Theorem~\ref{thm:inf} has
degree $7\cdot3^6$, $11\cdot5^5$, $17\cdot2^8$; for these $W_d$ was not computed. Open: the case $a=0$; the Wilson
primes of these rings that are not polynomials in $y$; and the infinitude of Wilson primes for other curves, in
particular in characteristic $2$ and for ordinary elliptic curves.

\subsection*{Acknowledgement} This work was carried out with the AI system Claude (Anthropic), which performed the
computations and the drafting under the author's direction.

\end{document}